\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor,tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Flags and faces of seven-polytopes with simple facets},
 pdfauthor={Mack Grenfell},
 pdfsubject={A linear bound for the number of complete flags of a class of seven-polytopes},
 pdfkeywords={convex polytope, complete flag, face numbers, flag numbers, hard Lefschetz theorem},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\Fnb}{F_{\mathrm{nb}}}
\newcommand{\al}{\alpha}
\newcommand{\ga}{\gamma}
\newcommand{\eps}{\varepsilon}
\newcommand{\sm}{\smallsetminus}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\newcommand{\dto}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.4ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{charcoal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.8ex plus -.3ex minus -.2ex}{.7ex plus .1ex}{\normalfont\normalsize\bfseries\color{charcoal}}}
\makeatother
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{22}{27}\selectfont\bfseries Flags and faces of seven-polytopes\\ with simple facets\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
Let $F(P)$ be the number of complete flags of a convex $d$-polytope $P$ and $N(P)$ the number of its nonempty faces. B\'ar\'any asked whether $F(P)\le C_dN(P)$ for a constant $C_d$ depending only on $d$. An earlier paper proved this for $d=5$ and $d=6$. In dimension seven the question remains open. We prove two partial results. First, there is a constant $C$ with $F\le CN$ for all seven-polytopes whose facets are all simple, or equivalently, whose vertex figures are all simplicial. Second, there is a constant $C$ with $F\le C(N+F_{\mathrm{nb}})$ for every seven-polytope, where $F_{\mathrm{nb}}$ counts the flags for which the interval between the vertex and the facet is not the face lattice of a simplex. So if $F/N$ is unbounded on a sequence of seven-polytopes, then a positive proportion of their flags is of this kind. The proof is by contradiction and gives no explicit constants. In the limit of a sequence of counterexamples, two inequalities for polytopes of dimension three and five leave only two local patterns, up to polarity. In one of them a Coxeter group of type $A_4$ acts on parts of the vertex figures and bounds their size. Two Euler relations then exclude both. The proofs have not been formalized.
\par\endgroup

\section{Results}\label{s:results}

A \emph{complete flag} of a convex $d$-polytope $P$ is a chain of nonempty proper faces, one of each dimension $0,\dots,d-1$. Let $F(P)$ be the number of complete flags and $N(P)$ the number of nonempty faces, including $P$ itself. B\'ar\'any asked whether for each $d$ there is a constant $C_d$ with
\begin{equation}\label{e:question}
 F(P)\le C_d\,N(P)\qquad\text{for every $d$-polytope $P$,}
\end{equation}
see Kalai \cite{kalaiblog}, \cite[Problem~20]{birthday}. Bondarenko and Poliakova \cite{bp} note that this holds for $d\le4$. The paper \cite{ff} proves it for $d=5$ and $d=6$. For $d=7$ it gives $F=O(N^{4/3})$ and
\begin{equation}\label{e:f23}
 f_{23}\le F\le10368\,f_{23},
\end{equation}
where $f_{ij}$ is the number of pairs of an $i$-face and a $j$-face containing it. So in dimension seven the question asks whether $f_{23}=O(N)$. We do not answer it. We prove \eqref{e:question} for a class of seven-polytopes and describe what a counterexample would have to look like.

\begin{theorem}\label{t:simple}
There is a constant $C$ such that $F(P)\le C\,N(P)$ for every convex seven-polytope $P$ all of whose facets are simple.
\end{theorem}

If $X\subset Y$ are faces, the \emph{face figure} $Y/X$ is a polytope of dimension $\dim Y-\dim X-1$ whose face lattice is the interval $[X,Y]$. All facets of $P$ are simple if and only if $H/v$ is a simplex for every facet $H$ and every vertex $v$ of $H$. This is also the condition that all vertex figures $P/v$ are simplicial. So the class in Theorem~\ref{t:simple} is closed under polarity. For its members $F=720f_{06}$, and the theorem says that $f_{06}=O(N)$.

The class contains all simple, all simplicial and all cubical seven-polytopes, but for these \eqref{e:question} was clear before. A simplicial seven-polytope has $F=7!\,f_6$, a simple one has $F=7!\,f_0$, and a cubical one has $F=2^6\,6!\,f_6$.

For the general statement we call a flag \emph{Boolean} if $H/v$ is a simplex, where $v$ is its vertex and $H$ its facet. Let $\Fnb(P)$ be the number of the other flags.

\begin{theorem}\label{t:general}
There is a constant $C$ such that $F(P)\le C\,\bigl(N(P)+\Fnb(P)\bigr)$ for every convex seven-polytope $P$.
\end{theorem}

Theorem~\ref{t:simple} is the case $\Fnb=0$. If $F\ge2CN$, then Theorem~\ref{t:general} gives $F\le\frac12F+C\Fnb$. Hence:

\begin{corollary}\label{c:positive}
Let $C$ be the constant of Theorem~\ref{t:general}. If a convex seven-polytope has $F>2CN$, then $\Fnb\ge F/(2C)$.
\end{corollary}

So a negative answer in dimension seven would need polytopes in which a fixed positive proportion of the flags is not Boolean. We cannot exclude this.

We found no earlier proof of Theorem~\ref{t:simple} or Theorem~\ref{t:general}, and nothing on this class. Our search covered the web and arXiv, but not the review databases or citation indexes.

\smallskip
\textbf{The proof.} We prove Theorem~\ref{t:general}. The only inequalities we need from the theory of polytopes are the planarity of the graph of a three-polytope and the following result.

\begin{theorem}[{\cite[Theorem~3]{ff}}]\label{t:polygons}
Let $\cU$ be a set of polygons, that is, of two-dimensional faces, of a convex five-polytope, and let $\partial\cU$ be the set of all edges of members of $\cU$. Then $|\cU|\le4\,|\partial\cU|$.
\end{theorem}

It is derived in \cite{ff} from Karu's hard Lefschetz theorem for nonrational polytopes \cite{karu}. For Theorem~\ref{t:simple} we need it only for simplicial five-polytopes. There the sheaf in the proof is the sheaf of conewise polynomials, and all that is used is that multiplication by the class of a strictly convex conewise linear function maps degree two onto degree three in the face ring modulo the linear forms. This is a case of the hard Lefschetz theorem for simplicial polytopes of Stanley \cite{stanley} and McMullen \cite{mcmullen}. So Theorem~\ref{t:simple} does not depend on \cite{karu}. A related inequality for complexes in Euclidean space is \cite[Corollary~4.8]{adiprasito}.

Suppose that Theorem~\ref{t:general} fails. We pass to the limit of a sequence of counterexamples. In the limit, at almost every incident pair of a vertex $v$ and a facet $H$, a face between $v$ and $H$ cannot have both finitely many vertices and lie in finitely many facets (Section~\ref{s:limit}). The two inequalities restrict which faces are of which kind, and a case analysis leaves two patterns up to polarity (Section~\ref{s:patterns}). Sections~\ref{s:links} and~\ref{s:special} determine the geometry around the finite faces, and in Section~\ref{s:euler} the Dehn--Sommerville equations give a contradiction.

\section{Pairs of a vertex and a facet, and the limit}\label{s:limit}

Let $P$ be a seven-polytope. For a face $Y$ let $p_Y$ be the number of its vertices and $q_Y$ the number of facets of $P$ that contain it. A \emph{pair} is a pair $(v,H)$ of a facet $H$ and a vertex $v$ of $H$ such that $H/v$ is a simplex. Let $M$ be the number of pairs. The interval $[v,H]$ of a pair has $6!$ complete flags, so
\begin{equation}\label{e:FM}
 F=720M+\Fnb .
\end{equation}
At each pair we label the six edges of $H$ at $v$ by the elements of $I=\{1,\dots,6\}$. The faces between $v$ and $H$ correspond to the subsets of $I$. We write $S$ also for the face that belongs to $S\subseteq I$. It has dimension $|S|$, the empty set is $v$, and $I$ is $H$. We write $123$ for $\{1,2,3\}$, and speak of $k$-sets for subsets of $I$ with $k$ elements. A face $Y$ belongs to at most $p_Yq_Y$ pairs. So
\begin{equation}\label{e:N}
 \sum_{(v,H)}\ \sum_{S\subseteq I}\frac1{p_Sq_S}\le N .
\end{equation}
We also need the faces at vertices of non-simple facets. If $H'/v$ is not a simplex, each face between $v$ and $H'$ lies in a complete flag of $[v,H']$, and such a flag has seven members. Hence
\begin{equation}\label{e:nb}
 \#\{(v,Y,H'):v\le Y\le H',\ H'/v\text{ is not a simplex}\}\le7\Fnb ,
\end{equation}
where $H'$ runs over the facets of $P$.

\textbf{Polarity.} The polar polytope $P^\circ$ has the same $F$, $N$, $\Fnb$ and $M$. The pair $(v,H)$ of $P$ is the pair $(H,v)$ of $P^\circ$. We keep the labels in such a way that the face $S$ of $P$ is the face $I\sm S$ of $P^\circ$. Then $p_S$ and $q_{I\sm S}$ change places.

\smallskip
\textbf{The limit.} Suppose that Theorem~\ref{t:general} is false. Then there are polytopes $P_n$ with $(N+\Fnb)/F\to0$. By \eqref{e:FM} $M\to\infty$, $N/M\to0$ and $\Fnb/M\to0$. Take the ultraproduct of the $P_n$ with their labelled pairs, for a nonprincipal ultrafilter on the integers. We keep the notation. The set $\Omega$ of pairs is now a hyperfinite set with $M$ elements, and $N/M$ and $\Fnb/M$ are infinitesimal. All statements above hold for internal sets and functions. Let $\mu$ be the Loeb measure \cite{loeb} on $\Omega$ that comes from the normalized counting measure. \emph{Finite} means bounded by a standard integer. \emph{Almost every} refers to $\mu$. A set $\{C\in\Omega:q_S\text{ finite}\}$ is a countable union of internal sets and so measurable. A subset of $\Omega$ is a null set if and only if for each standard $\eps>0$ it is contained in an internal set with at most $\eps M$ elements.

Let $C=(v,H)$ and $C'=(v,H')$, where $C$ is a pair and $H'$ is a facet containing $v$. We say that there is a \emph{move} from $C$ to $C'$ if $H$ and $H'$ have a common face $S\ge v$ with $q_S$ finite.

\begin{lemma}\label{l:limit}
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] For almost every pair there is no $S\subseteq I$ for which $p_S$ and $q_S$ are both finite.
\item[(b)] Let $0\le k\le6$. The number of all $(v,Y)$, where $Y$ is a $k$-face and $v$ a vertex of $Y$, divided by $M$, is infinitely close to $\int\sum_{|S|=k}1/q_S\,d\mu$, where $1/q_S=0$ if $q_S$ is infinite. For each standard $K>0$ at most $65M/K$ of the $(v,Y)$, over all $k$, have $q_Y>K$.
\item[(c)] Each set of full measure in $\Omega$ contains a set $\cG$ of full measure such that a move from a member of $\cG$ always leads to a member of $\cG$. In particular it leads to a pair.
\end{enumerate}
\end{lemma}
\begin{proof}
By \eqref{e:N} at most $K^2N$ pairs have a face $S$ with $p_S,q_S\le K$. Take the union over all standard $K$. This is (a).

The number of $(v,Y)$ is the sum of $1/q_Y$ over all triples $v\le Y\le H'$ with a facet $H'$. By \eqref{e:nb} the triples for which $(v,H')$ is not a pair contribute at most $7\Fnb$. The others contribute $\sum_{\Omega}\sum_{|S|=k}1/q_S$. This is the sum of a bounded internal function, so after division by $M$ its standard part is the integral of the standard part of the function. There are at most $64M+7\Fnb\le65M$ triples, and each $(v,Y)$ with $q_Y>K$ is in more than $K$ of them. This proves (b).

For (c) let $E$ be a null set and $K$ standard. We bound the number of pairs from which a move with $q_S\le K$ leads to $E$ or to some $(v,H')$ that is not a pair. Cover $E$ by an internal set with at most $\eps M$ elements. A member $(v,H')$ of it has $64$ faces $S$ between $v$ and $H'$, and those with $q_S\le K$ lie in at most $K$ facets. This gives at most $64K\eps M$ pairs. By \eqref{e:nb} the moves to non-pairs start from at most $7K\Fnb$ pairs. Since $\eps$ is arbitrary, the pairs from which a move leads to $E$ or to a non-pair form a null set. Start with the complement of the given set of full measure, add this null set, and repeat this countably often. The complement of the union is $\cG$.
\end{proof}

From now on we fix a set $\cG$ as in (c) whose members satisfy (a). We call its members \emph{good}. When a statement is proved for almost every pair, we replace $\cG$ by a smaller set of full measure as in (c), so that the statement holds for all good pairs. This happens only finitely often. If $C=(v,H)$ is good and $q_S$ is finite, then every facet $H'$ containing $S$ gives a good pair $(v,H')$. So $H'/S$ is a simplex for all these $H'$, and $P/S$ is a simplicial polytope.

At a pair let
\[
 \cA=\{S\subseteq I:q_S\text{ finite}\},\qquad \cA'=\{S\subseteq I:p_{I\sm S}\text{ finite}\}.
\]
So $\cA'$ is the family $\cA$ for the polar polytope. If $S\subset S'$, then $q_{S'}\le q_S$. So both families contain with a set all larger subsets of $I$. A five-dimensional face lies in two facets and an edge has two vertices, so both contain all $5$-sets. At good pairs, by (a),
\begin{equation}\label{e:compat}
 S\in\cA\ \Longrightarrow\ I\sm S\notin\cA' .
\end{equation}

\section{The possible patterns}\label{s:patterns}

\begin{lemma}\label{l:shrink}
At almost every pair every $5$-set contains at most one $4$-set that is not in $\cA$, and every $4$-set in $\cA$ contains at least two $3$-sets in $\cA$. The same holds for $\cA'$.
\end{lemma}
\begin{proof}
Let $K$ and $K'$ be standard. For the first statement let $v$ be a vertex and $X$ a three-dimensional face containing it. Let $\cU$ be the set of all five-dimensional faces $L>X$ that lie in a facet $H$ with $(v,H)\in\Omega$ and for which the two four-dimensional faces $L'$ with $X<L'<L$ have $q_{L'}>K'$. In the three-polytope $P/X$ the $L$ are edges and the $L'$ are their endpoints. A planar simple graph with $n$ vertices has at most $3n$ edges, so $|\cU|$ is at most three times the number of these $L'$. For each $(v,L')$ there are at most four such $X$, since $L'/v$ is a simplex with four vertices. By Lemma~\ref{l:limit}(b) the total of $|\cU|$ over all $(v,X)$ is at most $3\cdot4\cdot65M/K'$. Each $(v,L)$ belongs to at most two pairs. So the pairs at which some $5$-set contains two $4$-sets with $q>K'$ number at most $cM/K'$ with an absolute constant $c$. Let $K'\to\infty$.

For the second statement let $v$ be a vertex and $e$ an edge containing it. Let $\cU$ be the set of all four-dimensional faces $L>e$ that lie in a facet $H$ with $(v,H)\in\Omega$, with $q_L\le K$, and for which all three-dimensional faces $L'$ with $e<L'<L$ have $q_{L'}>K'$. Since $L/v$ is a simplex, there are three such $L'$. In the five-polytope $P/e$ the $L$ are triangles and the $L'$ are their edges. By Theorem~\ref{t:polygons} $|\cU|$ is at most four times the number of these $L'$. So the total of $|\cU|$ over all $(v,e)$ is at most $4\cdot3\cdot65M/K'$, and each $(v,L)$ belongs to at most $K$ pairs. A $4$-set with at most one $3$-subset in $\cA$ has three $3$-subsets that are not in $\cA$, and these have exactly one common element $e$. So the pairs at which there is a $4$-set $L$ with $q_L\le K$ and with at most one finite $3$-subset number at most $cKM/K'$ for every $K'$. Let $K'\to\infty$ and then take the union over all $K$.

For $\cA'$ apply this to the polar polytope.
\end{proof}

A \emph{perfect matching} of $I$ is a partition into three $2$-sets. We define three types of families.
\begin{center}\small
\begin{tabular}{@{}c@{\hspace{1.2em}}l@{\hspace{1.2em}}l@{}}
\toprule
type & $3$-sets in the family & $4$-sets in the family\\
\midrule
a & $12$ sets: those that contain a special pair & all\\
c & $8$ sets: those that contain no special pair & $12$ sets: those with exactly one special pair\\
r & $10$ sets such that every $2$-set lies in & all\\
 & exactly two of them and every $4$-set & \\
 & contains exactly two of them & \\
\bottomrule
\end{tabular}
\end{center}
In types a and c the three sets of a perfect matching are called the \emph{special pairs}. Families of type r exist. An example is given by the ten triangles of the triangulation of the projective plane with six vertices. We shall not need this.

\begin{proposition}\label{p:patterns}
At almost every pair one of the families $\cA,\cA'$ has type a and the other type c, with the same special pairs, or both have type r.
\end{proposition}
\begin{proof}
Put
\[
 G=\{e:|e|=2,\ I\sm e\notin\cA\},\qquad \cD=\{T:|T|=3,\ I\sm T\in\cA\},
\]
and define $G'$, $\cD'$ in the same way from $\cA'$. Lemma~\ref{l:shrink} and \eqref{e:compat} say the following.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(1)] $G$ is a matching: its members are disjoint. No member of $\cD$ contains a member of $G$. Every $2$-set that is not in $G$ lies in at least two members of $\cD$. The same holds for $G'$, $\cD'$.
\item[(2)] If $T\in\cD$, then $I\sm T\notin\cD'$. In particular $|\cD|+|\cD'|\le20$.
\end{enumerate}
Let $|G|\ge|G'|$. The other case is symmetric.

\emph{Let $|G|=3$}, say $G=\{12,34,56\}$. A $2$-set that is not in $G$ lies in exactly two $3$-sets that contain no member of $G$. So $\cD$ consists of all eight $3$-sets that contain no member of $G$. By (2) $\cD'$ is contained in the set of the other twelve. If $e\notin G$, then exactly two of the twelve contain $e$. For $e=13$ they are $123$ and $134$. We claim that $G'$ is empty. If $13\in G'$, then $123\notin\cD'$. Hence $23$ lies in at most one member of $\cD'$ and belongs to $G'$, but $13$ and $23$ are not disjoint. If $12\in G'$, then $123\notin\cD'$ and therefore $13\in G'$, again a contradiction. By symmetry $G'=\emptyset$. So both sets just mentioned are in $\cD'$ for every $e\notin G$, and $\cD'$ consists of all twelve. The complement of a $3$-set contains a special pair if and only if the set itself does. Hence $\cA$ has type c and $\cA'$ has type a.

\emph{Let $|G|\le2$.} We first show that $|\cD|,|\cD'|\ge10$. If $|G|\le1$, then (1) gives $3|\cD|\ge2\cdot14$. If $G=\{34,56\}$, then $35$ lies in only two $3$-sets that contain no member of $G$, namely $135$ and $235$. The same holds for $36,45,46$. So $\cD$ contains the eight sets $\{a,b,c\}$ with $a\in12$, $b\in34$, $c\in56$. It also contains at least two of the sets $12x$. The other sets are not allowed. The same argument applies to $\cD'$. By (2) now $|\cD|=|\cD'|=10$, and $\cD'$ consists of all $T$ with $I\sm T\notin\cD$. Each $3$-set contains three $2$-sets, which makes $30$ incidences for $\cD'$. For a $2$-set $e\notin G'$ let the \emph{excess} of $e$ be the number of members of $\cD'$ that contain it, minus two. The excesses are nonnegative, and their sum is $30-2(15-|G'|)=2|G'|$.

Suppose $G=\{34,56\}$. The $3$-subsets of $1234$ and of $1256$ are the complements of the eight sets that contain a member of $G$. So they are in $\cD'$. The set $12$ lies in four of them. If $|G'|=2$, then $\cD'$ has the form that we have found for $\cD$, now with exactly two of the sets $12x$, and in such a family no $2$-set lies in more than three members. So $|G'|\le1$. Since $12$ has excess two, $|G'|=1$ and all other excesses are zero. The two remaining members of $\cD'$ are subsets of $3456$ and contain $34$ or $56$. But $34$ lies in $134$ and $234$, and $56$ in $156$ and $256$, so one of them would have positive excess. This is a contradiction.

Suppose $G=\{56\}$. The four sets $56j$ are not in $\cD$, so $\cD'$ contains all $3$-subsets of $1234$. Each $2$-subset of $1234$ lies in two of these. So each further member of $\cD'$ of the form $5ij$ or $6ij$ with $i,j\in1234$ adds one to an excess. For at least three $j\in1234$ the set $5j$ is not in $G'$ and lies in two members of $\cD'$. At most one of these is $56j$. So there are at least two members $5ij$, and in the same way at least two members $6ij$. The sum of the excesses is at least four. But it is $2|G'|\le2$, a contradiction.

So $G=G'=\emptyset$. The excesses for $\cD'$ are all zero, and the same holds for $\cD$. That is, each $2$-set lies in exactly two members of $\cD$ and of $\cD'$. The $3$-sets in $\cA$ are the complements of the members of $\cD$, and by (2) they are the $3$-sets that are not in $\cD'$. A $2$-set lies in four $3$-sets, so in exactly two of $\cA$. The $4$-set $I\sm e$ contains the $3$-set $I\sm T$ if and only if $e\subset T$, so it contains exactly two $3$-sets of $\cA$. Hence $\cA$ has type r, and by symmetry $\cA'$ too.
\end{proof}

Three programs confirm the proposition by enumeration, see Section~\ref{s:scope}. We now shrink $\cG$ so that every good pair has one of the types. By the \emph{type} of a pair we mean the type of $\cA$. We call a pair \emph{special} in type a and \emph{normal} in types c and r. We call a set $S$ or its face finite if $q_S$ is finite. Whether a face is finite does not depend on the pair.

We list some consequences. In types c and r every finite $4$-set contains exactly two finite $3$-sets. In type a the three unions of two special pairs contain four finite $3$-sets. We call these $4$-sets \emph{full}. The other twelve contain one special pair, and exactly two finite $3$-sets, whose intersection is the special pair. If a $2$-set is finite, all four $3$-sets that contain it are finite. So the type is a, and the $2$-set is a special pair. No $1$-set is finite.

\section{The figures of finite three-dimensional faces}\label{s:links}

Let $T$ be a finite $3$-set at a good pair $(v,H)$. The figure $P/T$ is a three-polytope. Its facets come from the $q_T$ facets containing $T$, and by the choice of $\cG$ they all give good pairs and are triangles. So the boundary $\Sigma_T$ of $P/T$ is a triangulated two-sphere with $q_T$ triangles, and by Euler's formula its number of vertices is
\begin{equation}\label{e:VT}
 V_T=\tfrac12q_T+2 .
\end{equation}
A vertex of $\Sigma_T$ is a four-dimensional face $L>T$. It is finite, and $L=T\cup j$ at each facet containing it. If $L$ is not full, it contains exactly one further finite three-dimensional face with vertex $v$. This is $L\sm q$ for a unique $q\in T$, and we say that the vertex $L$ of $\Sigma_T$ has the \emph{colour} $q$. The elements of $T$ stand here for the edges of $T$ at $v$. If $L$ is full, we call the vertex \emph{uncoloured}. The colour depends on $v$, $T$ and $L$, but not on a facet.

Consider the triangle of $\Sigma_T$ that belongs to $H$.
\begin{itemize}\setlength{\itemsep}{1pt}
\item If $(v,H)$ is normal, its vertices have the three different colours. In type r the $2$-set $T\sm q$ lies in exactly one finite $3$-set besides $T$, for each $q\in T$. In type c let $T=135$. The vertices $2,4,6$ have the colours $1,3,5$.
\item If $(v,H)$ is special, one vertex is uncoloured and the two others have the same colour. For $T=123$ the vertex $4$ is uncoloured, and $5$ and $6$ have the colour $3$.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,line width=.6pt,
 col/.style={circle,draw=black,fill=black,text=white,inner sep=0pt,minimum size=11.5pt,font=\footnotesize},
 unc/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=11.5pt}]
 \begin{scope}[shift={(0,-.1)}]
  \node[col] (a) at (90:1) {1};\node[col] (b) at (210:1) {2};\node[col] (c) at (330:1) {3};
  \draw (a)--(b)--(c)--(a);
  \node[font=\small,anchor=base] at (0,-1.6) {normal};
 \end{scope}
 \begin{scope}[shift={(3.4,-.1)}]
  \node[unc] (a) at (90:1) {};\node[col] (b) at (210:1) {3};\node[col] (c) at (330:1) {3};
  \draw (a)--(b);\draw (a)--(c);\draw[line width=1.3pt] (b)--(c);
  \node[font=\small,anchor=base] at (0,-1.6) {special};
 \end{scope}
 \begin{scope}[shift={(8.6,-.05)}]
  \node[col] (o) at (0,0) {3};
  \node[col] (a) at (90:1.9) {3};\node[col] (b) at (210:1.9) {3};\node[col] (c) at (330:1.9) {3};
  \foreach \i/\j/\w/\ang in {a/b/x/150,b/c/y/270,c/a/z/30}{
    \node[unc] (\w) at (\ang:.62) {};
    \draw (\w)--(\i);\draw (\w)--(\j);\draw (\w)--(o);
    \draw[line width=1.3pt] (\i)--(\j);}
  \foreach \i in {a,b,c}{\draw[line width=1.3pt] (o)--(\i);}
  \draw[densely dashed] (a)--(90:2.65);\draw[densely dashed] (b)--(210:2.65);\draw[densely dashed] (c)--(330:2.65);
 \end{scope}
\end{tikzpicture}
\caption{Left: a normal and a special triangle of $\Sigma_T$ for $T=123$. White vertices are uncoloured. Right: the whole sphere $\Sigma_T$ at a special pair, as found in Lemma~\ref{l:rigid}. The dashed edges lead to a fourth white vertex at infinity. The heavy edges form the graph $\Gamma_T=K_4$.}\label{f:link}
\end{figure}

\begin{lemma}\label{l:same}
Let $T$ be a finite $3$-set at a good pair $(v,H)$. Then the pairs $(v,H')$ with $H'>T$ are all normal or all special. The same holds for a finite $4$-set.
\end{lemma}
\begin{proof}
Two triangles of $\Sigma_T$ with a common edge see the same colours at the ends of this edge. In a normal triangle the two ends of each edge have two different colours. In a special triangle no edge has this property. So the two triangles are of the same kind. Any two triangles are joined by a chain of triangles in which neighbours share an edge. A finite $4$-set contains a finite $3$-set $T$, and all facets containing the $4$-set contain $T$.
\end{proof}

\begin{lemma}\label{l:four}
At almost every pair, for each finite $3$-set $T$ and each $q\in T$, at most four vertices of $\Sigma_T$ have the colour $q$.
\end{lemma}
\begin{proof}
Let $K<K'$ be standard. Let $\cT$ be the set of all triples $v<e<T$ of a vertex, an edge and a three-dimensional face with the following property: $q_T\le K$, the face $T$ lies in some $H$ with $(v,H)\in\Omega$, and there are at least five four-dimensional faces $L>T$, each in some $H$ with $(v,H)\in\Omega$, such that the two three-dimensional faces $L'\ne T$ with $e<L'<L$ have $q_{L'}>K'$. Fix $v$ and $e$ and let $\cU$ be the set of all these $L$, for all $T$ with $(v,e,T)\in\cT$. In $P/e$ they are triangles. In each of them exactly one edge has $q\le K$, namely the edge given by $T$. So $L$ determines $T$. Summing over $(v,e)$ we get $\sum|\cU|\ge5|\cT|$. The edges of the triangles are given by the $T$ and by three-dimensional faces $L'$ with $q_{L'}>K'$. By Lemma~\ref{l:limit}(b) the total number of $(v,e,L')$ is at most $3\cdot65M/K'$. So Theorem~\ref{t:polygons} gives
\[
 5|\cT|\le\sum|\cU|\le4\bigl(|\cT|+195M/K'\bigr),
\]
and $|\cT|\le780M/K'$. Each $(v,T)$ with $q_T\le K$ belongs to at most $K$ pairs. So the pairs at which some $(v,e,T)\in\cT$ occurs number at most $780KM/K'$.

Suppose that at a good pair $T$ is finite and five vertices $L$ of $\Sigma_T$ have the colour $q$. Let $e$ be the edge $q$ of $T$ at $v$. The finite $3$-subsets of $L$ are $T$ and $L\sm q$. So the two others, which are the $L'\neq T$ with $e<L'<L$, are infinite. Thus there is a standard $K$ such that $(v,e,T)\in\cT$ for all standard $K'>K$. By the last estimate this happens only on a null set.
\end{proof}

\section{Special pairs}\label{s:special}

At a special pair let $12$, $34$, $56$ be the special pairs of $I$. We call a $3$-set \emph{transversal} if it contains none of them. By the definition of type a, the transversal $3$-sets are exactly the infinite ones.

\begin{lemma}\label{l:six}
At almost every special pair $q_L=6$ for each finite $4$-set $L$ that is not full.
\end{lemma}
\begin{proof}
\emph{Step 1: $q_L\le6$.} Let $T=123$ and $L=1235$. All other cases are the same up to labelling. By Lemma~\ref{l:same} all triangles of $\Sigma_T$ are special. Two triangles with a common edge have a coloured vertex in common, so all coloured vertices of $\Sigma_T$ have the same colour. By Lemma~\ref{l:four} there are at most four. Let $\Gamma_T$ be the graph that $\Sigma_T$ induces on them. Around the coloured vertex $L$ coloured and uncoloured vertices alternate. So the degree of $L$ in $\Sigma_T$, which is $q_L$, is twice its degree in $\Gamma_T$, and this is at most $2\cdot3$.

\emph{Step 2: the spheres of transversal sets.} Let $W$ be the set of all good special pairs. Divide it into $15$ measurable sets according to the perfect matching formed by the special pairs. Let $\eps>0$ be standard. Choose an internal subset of each of the $15$ sets such that their union $D$ satisfies $\mu(W\sm D)<\eps$. Let $v$ be a vertex and $Y>v$ a three-dimensional face. The boundary of the three-polytope $P/Y$ is a two-sphere divided into polygons. Let $\Sigma$ be the subcomplex that consists of the faces $H/Y$ with $(v,H)\in D$ for which $Y$ is transversal at $(v,H)$, with their edges and vertices. It is internal, since on $D$ the special pairs are given by an internal function. The faces of $\Sigma$ are triangles. Its vertices are finite $4$-sets $L\supset Y$ that are not full. By Step~1, which we may assume for all good special pairs, each of them lies in $q_L\le6$ faces of the sphere.

A vertex of $\Sigma$ is a \emph{boundary vertex} if it lies in a face $H'/Y$ of the sphere that is not in $\Sigma$, and otherwise an \emph{interior vertex}. Let $L$ be a boundary vertex, let $H'$ be as in this definition and let $H/Y$ be a triangle of $\Sigma$ that contains $L$. Since $L$ is finite, there is a move from $(v,H)$ to $(v,H')$. So $(v,H')$ is good, and it is special by Lemma~\ref{l:same}. Now $Y$ is infinite, since it is transversal at $(v,H)$, and so it is transversal at $(v,H')$. Since $H'/Y$ is not in $\Sigma$, it follows that $(v,H')\in W\sm D$. A pair has at most $60$ choices of $Y\subset L\subset I$. So the number of all $(v,Y,L)$ for which $L$ is a boundary vertex is at most $60\eps M$.

\emph{Step 3: an Euler count.} Let $\Sigma$ have $V$ vertices, $B$ of them boundary vertices, $E$ edges, $E_1$ of them in only one triangle of $\Sigma$, and $\Delta$ triangles. Let $t_x$ be the number of triangles of $\Sigma$ at a vertex $x$. Then $3\Delta=\sum_xt_x=2E-E_1$, and the Euler characteristic $\chi=V-E+\Delta$ satisfies
\[
 \sum_x(6-t_x)=6V-3\Delta=6\chi+3E_1 .
\]
The ends of an edge that is in only one triangle of $\Sigma$ are boundary vertices. At most six edges of the sphere meet at a vertex of $\Sigma$, so $E_1\le3B$. A component of $\Sigma$ without boundary vertices is the whole sphere. Every other component has Euler characteristic at most one. So $\chi\le2+B$. Since $t_x\le6$ for all $x$,
\begin{equation}\label{e:gb}
 \sum_{x\text{ interior}}(6-t_x)\le6\chi+9B\le12+15B .
\end{equation}
Now sum over all $(v,Y)$ for which $\Sigma$ is not empty. These $Y$ are infinite, so by Lemma~\ref{l:limit}(b) their number divided by $M$ is infinitesimal. Hence there are at most $901\eps M$ interior vertices with $q_L=t_L<6$. 

Let $L$ be a $4$-set that is finite, not full, and with $q_L<6$ at a pair $(v,H)\in D$. It contains a transversal $3$-set $Y$. So $L$ is a vertex of the complex $\Sigma$ for $(v,Y)$, either a boundary vertex or an interior vertex with $q_L<6$. Each $(v,L)$ is in at most five pairs. So such pairs number at most $5\cdot961\,\eps M$. Since $\mu(W\sm D)<\eps$ and $\eps$ is arbitrary, the lemma follows.
\end{proof}

\begin{lemma}\label{l:rigid}
At almost every special pair every finite $3$-set has $q_T=12$, every full $4$-set has $q_L=3$, and every special pair, as a $2$-set, has $q\le30$.
\end{lemma}
\begin{proof}
Consider a good pair. By Lemma~\ref{l:six} and Step~1 of its proof every vertex of $\Gamma_T$ has degree three, and $\Gamma_T$ has at most four vertices. So it is the complete graph $K_4$. Every triangle of $\Sigma_T$ has exactly one uncoloured vertex, and two triangles that share an edge from an uncoloured to a coloured vertex have the same uncoloured vertex. So each of the regions into which $\Gamma_T$ divides the sphere consists of the triangles around one uncoloured vertex. A plane drawing of $K_4$ has four regions, each bounded by three edges. So the uncoloured vertices have degree three and there are $4\cdot3=12$ triangles, see Figure~\ref{f:link}. A full $4$-set $L$ contains a finite $3$-set $T$ and is an uncoloured vertex of $\Sigma_T$. Hence $q_L=3$.

It remains to study the four-polytope $P/12$. For the moment we do not know that it is simplicial. We consider those of its facets that come from good special pairs $(v,H)$ for which $12$ is a special pair. Call them \emph{regular}. A regular facet is a tetrahedron. Let $12$, $34$, $56$ be the special pairs at $(v,H)$. The tetrahedron has the vertices $3,4,5,6$, and we call its opposite edges $34$ and $56$ special. By what we have shown, the number of facets of $P/12$ around an edge of the tetrahedron is $q_{1234}=q_{1256}=3$ for the special edges and $q_{1235}=6$, and likewise $6$, for the four others.

We claim that the four neighbours of a regular facet are regular, and that a special edge of the facet that lies in the common triangle is also special in the neighbour. By symmetry take the triangle $345$ and the neighbour given by $H'$. Then $H\cap H'$ is the $5$-set $12345$, which is finite. So $(v,H')$ is good, and it is special by Lemma~\ref{l:same}. The $4$-set $1235$ is not full, its finite $3$-subsets are $123$ and $125$, and this is a statement about faces. So at $(v,H')$ the special pair contained in $1235$ is the intersection $12$ of these two sets. The $4$-set $1234$ is full, which is again a statement about faces. So it is the union of two special pairs at $(v,H')$, and $34$ is special. This proves the claim.

A \emph{chamber} is a tuple $(\tau,e,f,a,b)$ where $\tau$ is a regular facet, $e$ and $f$ are its two special edges in some order, $a$ is a vertex of $e$ and $b$ a vertex of $f$. We define four involutions on the set of chambers. The involution $s_1$ replaces $a$ by the other end of $e$, and $s_4$ replaces $b$ by the other end of $f$. The involution $s_2$ replaces $\tau$ by its neighbour at the triangle $f\cup a$ and keeps $f,a,b$. The new $e$ is the special edge opposite to $f$. It contains $a$, because $f\cup a$ is a triangle of the new tetrahedron. Similarly $s_3$ replaces $\tau$ by its neighbour at $e\cup b$ and keeps $e,a,b$. By the claim these maps are defined. We check the relations
\[
 (s_1s_2)^3=(s_2s_3)^3=(s_3s_4)^3=1,\qquad s_1s_3=s_3s_1,\quad s_1s_4=s_4s_1,\quad s_2s_4=s_4s_2 .
\]
The three commutation relations are clear from the definitions. The involutions $s_1$ and $s_2$ keep $f$ and $b$. Applied in turn, they go around the edge $f$, and since $f$ lies in three tetrahedra, three applications of $s_1s_2$ lead back to the start. The same holds for $s_3$ and $s_4$ with the edge $e$. The involutions $s_2$ and $s_3$ keep $a$ and $b$. Applied in turn, they go around the edge $ab$, which is not special and lies in six tetrahedra. After six steps we are back at $\tau$ with the same $a$ and $b$, and so with the same $e$ and $f$.

These are the relations of the Coxeter group of type $A_4$, which is the symmetric group on five letters and has $120$ elements. So the orbit of a chamber has at most $120$ elements. With $(\tau,e,f,a,b)$ it contains the four chambers with the same $\tau,e,f$. So at most $30$ tetrahedra occur in the orbit. They form a finite and therefore internal set of facets of $P/12$. With a facet this set contains its neighbours, since $s_2$ and $s_3$ together with $s_1$ and $s_4$ cross all four triangles. The facets of a polytope are connected through common ridges, so these are all facets of $P/12$. Hence $q_{12}\le30$.
\end{proof}

\section{Two Euler relations}\label{s:euler}

Let $\Delta$ be a simplicial five-sphere with $g_i$ simplices of dimension $i$. The Dehn--Sommerville equations give
\begin{equation}\label{e:ds}
 g_2=g_5+2g_1-2g_0,\qquad g_3=3g_5+g_1-g_0 .
\end{equation}
Indeed, in terms of the $h$-vector $(1,h_1,h_2,h_3,h_2,h_1,1)$ we have $g_0=h_1+6$, $g_1=h_2+5h_1+15$, $g_5=2+2h_1+2h_2+h_3$, $g_2=h_3+4h_2+10h_1+20$ and $g_3=3h_3+7h_2+10h_1+15$.

For each vertex $v$ of $P$ triangulate the boundary of the six-polytope $P/v$ without new vertices by pulling its vertices in a fixed order. We get a simplicial five-sphere $\Delta_v$. Its simplices of dimension five in a facet $A=H/v$ correspond to different chains $A=A_0>A_1>\dots>A_5$, where $A_{i+1}$ is a facet of $A_i$ that does not contain the first vertex of $A_i$. So there are at most as many as $A$ has complete flags. If $A$ is a simplex, it is not divided. Hence in all $\Delta_v$ together at most $\Fnb$ simplices of dimension five, and at most $64\Fnb$ simplices of any dimension, lie in facets that do not come from pairs. The remaining simplices are the faces $S>v$ of $P$ that belong to pairs. A face of $P$ of dimension $k$ gives a simplex of dimension $k-1$.

Now sum \eqref{e:ds} over all $v$, divide by $M$ and take standard parts. The terms of size $O(\Fnb)$ disappear. The total of $g_5$ gives $1$. The total of $g_0$ is $2f_1(P)\le2N$ and gives $0$. Let $x$ be the normalized total of $g_1$. By Lemma~\ref{l:limit}(b), whose integrals count the same faces up to $O(\Fnb)$, and \eqref{e:ds}
\begin{equation}\label{e:totals}
 \int\sum_{|S|=2}\frac1{q_S}\,d\mu=x,\qquad \int\sum_{|T|=3}\frac1{q_T}\,d\mu=1+2x,\qquad \int\sum_{|L|=4}\frac1{q_L}\,d\mu=3+x .
\end{equation}

Let $\al$, $\ga$, $\rho$ be the measures of the sets of pairs of type a, c, r. So $\al+\ga+\rho=1$. We count in two ways the incident pairs of a finite three-dimensional and a four-dimensional face at a vertex. For a standard $K$ let $\cT_K$ be the internal set of all $(v,T)$ with a three-dimensional face $T>v$, with $q_T\le K$ and such that $(v,H)\in\Omega$ for all facets $H>T$. If $(v,T)\in\cT_K$ and $L>T$ is a four-dimensional face, all facets containing $L$ give pairs too. So
\[
 \sum_{(v,H)\in\Omega}\ \sum_{T:\,(v,T)\in\cT_K}\frac{V_T}{q_T}\ =\sum_{(v,T)\in\cT_K}V_T\ =\sum_{(v,H)\in\Omega}\ \sum_{|L|=4}\frac{\#\{T\subset L:(v,T)\in\cT_K\}}{q_L} ,
\]
where $V_T$ is the number of four-dimensional faces $L>T$, as in \eqref{e:VT}. The summands $V_T/q_T=\frac12+2/q_T$ and $1/q_L$ are bounded. Divide by $M$, take standard parts and let $K\to\infty$. At a good pair every finite $T$ is in $\cT_K$ for large $K$. A finite $4$-set contains two finite $3$-sets, or four if it is full. We get
\[
 \int\sum_{T\text{ finite}}\Bigl(\frac12+\frac2{q_T}\Bigr)d\mu=2\int\sum_{|L|=4}\frac1{q_L}\,d\mu+2\int\sum_{L\text{ full}}\frac1{q_L}\,d\mu .
\]
The types a, c, r have $12$, $8$, $10$ finite $3$-sets. At a special pair there are three full $4$-sets, with $q_L=3$ by Lemma~\ref{l:rigid}. With \eqref{e:totals} this becomes
\[
 6\al+4\ga+5\rho+2(1+2x)=2(3+x)+2\al .
\]
Since $4\al+4\ga+4\rho=4$, we obtain $\rho+2x=0$. Both terms are nonnegative, so $\rho=0$ and $x=0$. On the other hand, by Lemma~\ref{l:rigid} the three special pairs of $I$ at a special pair have $q\le30$, so $x\ge3\al/30$. Hence $\al=0$.

So $\cA$ has type c at almost every pair. The whole argument applies to the polar polytopes $P_n^\circ$ with the same $\Omega$, $M$, $N$ and $\Fnb$. So $\cA'$ has type c at almost every pair as well. But by Proposition~\ref{p:patterns} $\cA'$ has type a if $\cA$ has type c. Since $\mu(\Omega)=1$, this is a contradiction. It proves Theorem~\ref{t:general} and with it Theorem~\ref{t:simple}.\hfill$\square$

\medskip
If all facets of the $P_n$ are simple, then all $P_n/v$ are simplicial, and Theorem~\ref{t:polygons} was applied only to figures $P/e$ of edges, which are then simplicial five-polytopes. The same holds for the polars. This confirms the remark in Section~\ref{s:results} that Theorem~\ref{t:simple} needs only the hard Lefschetz theorem for simplicial polytopes.

\section{What has been checked, and what is open}\label{s:scope}

\textbf{No formal proof.} Nothing in this paper is checked in Lean. The proofs use Theorem~\ref{t:polygons}, which is proved in \cite{ff} but not formalized there either. The result \eqref{e:f23} is quoted for orientation and is not used.

\smallskip\textbf{Programs.} Proposition~\ref{p:patterns} is proved above by hand. Three programs, written independently of each other and before this proof, enumerate all families with the properties in Lemma~\ref{l:shrink}, two of them in C\texttt{++} and one in Python. There are $46237$ of them, in $150$ classes under relabelling. The programs find exactly the pairs of families in the proposition that satisfy \eqref{e:compat}. A fourth program repeats the count in terms of $G$ and $\cD$. It also tests, in exact arithmetic, the statements on colours in Section~\ref{s:links}, the relations \eqref{e:ds} on simplicial and on pulled spheres, \eqref{e:FM}, \eqref{e:N} and \eqref{e:nb} on seven polytopes of dimension seven, the inequality \eqref{e:gb} on random sets of triangles, an explicit complex with $30$ tetrahedra and $120$ chambers as in Lemma~\ref{l:rigid}, and the linear system behind Theorem~\ref{t:polygons} for some cyclic polytopes. These are tests of the text and not part of the proofs. The programs and their output are at \href{https://github.com/macklpgr/flags-dimension-seven}{github.com/macklpgr/flags-dimension-seven}.

\smallskip\textbf{Open.} We do not know whether \eqref{e:question} holds for $d=7$, or for any $d\ge7$. By Corollary~\ref{c:positive} the missing case in dimension seven is that of polytopes in which a positive proportion of the flags is not Boolean. For such flags the interval $[v,H]$ is the face lattice of a five-polytope that is not a simplex, and it can have arbitrarily many faces. The argument above has nothing to say about it. We also have no explicit constant in Theorem~\ref{t:simple}. The proof could be rewritten with explicit thresholds in place of the limit, but we have not done so.

\section*{Contributions and use of AI}

The mathematics was found and written by AI systems run by Mack Grenfell. Claude Opus 5.6 found the theorems and their proofs and wrote the paper and the programs. This work builds on results found by GPT-6.3 Astra, which are published in \cite{ff}, in particular on Theorem~\ref{t:polygons}. Three separate Claude Opus 5.6 reviewers read a draft, two of them including Theorem~\ref{t:general}. They found gaps in the wording but no wrong step. After that Claude Opus 5.6 derived the proof again and rewrote it for this paper: both theorems are now proved together, only planarity and Theorem~\ref{t:polygons} are used as inequalities, and the case analysis is done by hand. The three reviewers have not seen this version. No person has checked the proofs. The paper has not been peer reviewed.

\begingroup\small\raggedright

\endgroup
\end{document}